\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N_0}
\newcommand{\R}{\mathbb R}
\newcommand{\Bplus}{B_{+}}

\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\definecolor{sea}{HTML}{157268}
\definecolor{clay}{HTML}{AA4A26}
\hypersetup{pdftitle={Scaling fields and winding in critical percolation},pdfauthor={Yan Ru Pei},pdfkeywords={critical percolation, winding, Riemann surfaces, conformal field theory, compact semigroups, Dehn twists}}
\title{\bfseries Scaling fields and winding in critical percolation}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25778085}{\nolinkurl{https://doi.org/10.5281/zenodo.25778085}}}
\date{December 2026\releaseDOI}
\begin{document}
\maketitle
\begin{abstract}
What does a positive annulus allow us to recover about a field? For a strongly continuous semigroup compact at positive times, we characterize the linear responses on the union of its positive-time ranges whose dilates span a finite-dimensional space. A recurrence at one positive step with nonzero constant term forces a unique continuous extension supported on finitely many spectral blocks. Applied to the radial realization of ordinary critical percolation connectivities, this gives a converse test for scaling fields. We then retain the winding classes of all open walks between two marked sites on a triangular torus. In any bounded realization of the specified measurements, a full turn contains a complemented bilateral shift, and inserting any positive integer number of fixed collars fails to be weakly compact. The obstruction already holds at fine mesh and passes to coordinatewise subsequential limits.
\end{abstract}

\section{Two measurements across a cut}

Place two marked points on a torus, on opposite sides of a short cylinder. Ask first whether the points belong to the same open cluster. Now choose lifts of both points and ask a second question. If one follows an open walk from the first point to the second, which translates of the chosen lift can one reach?

The first experiment forgets a full turn of the cylinder. In the second experiment, even when there is just one possible endpoint in the cover, the turn can move that endpoint. Repeating the turn gives distinguishable measurements for arbitrarily many integers. To understand what this costs in a space of states, one needs a bound on \emph{linear combinations} of the measurements. We obtain such a bound using two marks and one sufficiently wide rectangular torus.

We begin with the ordinary experiment. A field at a circular cut is tested by pairing it with what lies outside the cut. A positive collar between the field and the exterior acts by a radial evolution $S(t)$, where $t$ is logarithmic scale. A pure power of scale gives a one-dimensional orbit of responses. A power times a polynomial in $t$ gives a finite-dimensional orbit. We ask the converse question without specifying the exponents or postulating continuity of a candidate response.

\begin{itemize}[leftmargin=1.45em,itemsep=3pt]
\item Theorem~\ref{thm:finite} gives a criterion on the entire space of exteriors behind positive collars. It uses compactness of positive radial evolution. Proposition~\ref{prop:dense} gives a sufficient estimate if only a dense list of tests is available.
\item Theorem~\ref{thm:turn} shows why compactness cannot be imposed on every enlargement of the observables. For relative winding, the action of one turn contains the shift on $\ell^1(\Z)$ as an equivariant direct summand. The same two-point measurement obstructs weak compactness after lengthening the cylinder.
\end{itemize}

The first statement applies to the Hilbert realization in \cite[Theorem~2.1]{Disk}, taking that preprint's construction as input. The second uses only independent critical triangular sites and planar crossing estimates. It needs neither a conformally invariant limit for relative winding nor an identification of a space of states at different genera.

\paragraph{Relation to earlier work.}
Finite-dimensional symmetry orbits already play a role in field reconstruction. Henriques and Tener \cite[Definition~6.2 and Lemma~6.3]{HT} identify finite vectors in an inverse limit of vacuum sectors using local changes of coordinate. Here the objects are linear responses on a union of ranges. One common dilation suffices even in the presence of nilpotent parts. Automatic continuity of a finite-rank intertwiner under a spectral condition is classical \cite[Theorem~3.1]{Grabiner}. We explain the overlap in Section~\ref{sec:response}. Our response starts on a possibly incomplete space.

Pinson \cite{Pinson} studied torus winding in critical percolation. Arguin \cite[Sections~1--2]{Arguin} records the subgroup generated by closed cycles of a Fortuin--Kasteleyn configuration. Pruessner and Moloney \cite[Section~2.1]{PM} track displacements relative to a root to detect winding at gluing. The distinction we use can be seen inside a single connected cluster. Its closed walks give a subgroup $H$ of $\Z^2$. The open walks between the two marks give a \emph{coset} of $H$ once the lifts are fixed. Even when $H=0$, the coset can change under a twist. It is precisely this case that gives a bounded projection onto a shift.

\section{Responses behind positive collars}\label{sec:response}

Let $B$ be a complex Banach space and $S(t)$ a strongly continuous semigroup of bounded operators with $S(0)=I$. In this section assume $S(t)$ compact for all $t>0$. Put
\[
 \Bplus=\bigcup_{s>0}S(s)B .
\]
The ranges are nested, so this is a linear space. It is dense by continuity at zero. We allow an arbitrary complex linear functional $f$ on $\Bplus$. Its dilation orbit consists of the functionals $fS(t)$ for $t\geq0$. We use complex linear duals throughout.

For $h>0$ write $T=S(h)$. For a finite set $D$ of nonzero eigenvalues of $T$, let $P_D$ be the sum of their Riesz projections. A functional $g\in B'$ is supported on these blocks if $g=gP_D$. By the compact operator spectral theorem, $P_D B$ is finite dimensional and $T$ on $(I-P_D)B$ has none of the eigenvalues in $D$. No spanning assertion about all the blocks is required.

\begin{theorem}\label{thm:finite}
For $f:\Bplus\to\C$ linear, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item The dilation orbit spans a finite-dimensional space.
\item For some $h>0$ and some polynomial $p$ with $p(0)\ne0$,
\begin{equation}\label{eq:rec}
                 f\big(p(S(h))x\big)=0\qquad(x\in\Bplus).
\end{equation}
\item The functional extends continuously to $B$ and, for some $h>0$, its extension is supported on finitely many nonzero spectral blocks of $S(h)$.
\end{enumerate}
The extension is unique. In \textup{(ii)} the step may then be chosen arbitrarily, with the polynomial allowed to depend on it. For a specified recurrence the support in \textup{(iii)} can be taken to be the nonzero eigenvalues at which $p$ vanishes.
\end{theorem}

\begin{proof}
Assume (i). On the span $V$ of the orbit, precomposition by $S(t)$ defines an algebraic semigroup $A(t)$. The kernels $\ker A(t)$ increase with $t$. Choose $h_0>0$ at which the kernel has minimal dimension. Then $\ker A(h_0)$ is the intersection of the kernels at all positive times. This intersection vanishes because each $x=S(s)y$ is $S(s/2)$ applied to an element of $\Bplus$. Given $h>0$, subdivide it into steps smaller than $h_0$. Hence $A(h)$ is invertible. Its characteristic polynomial gives \eqref{eq:rec}, using $p=1$ for the zero space.

Now assume (ii). Take $D$ as in the last sentence of the theorem, put $P=P_D$ and $Y=(I-P)B$. All the shifts commute with $P$, since they commute with the resolvent of $T$. On $Y$ the operator $p(T)$ is invertible by spectral mapping, including at the possible spectral value zero of $T$. For $x=S(s)y$,
\begin{equation}\label{eq:lift}
 (I-P)x=p(T)\underbrace{S(s)\big(p(T)|_Y\big)^{-1}(I-P)y}_{\displaystyle\in\Bplus}.
\end{equation}
We solve on the complete space $Y$ and put back the collar before testing with $f$. Hence $f(x)=f(Px)$. The space $PB$ lies in $\Bplus$, since $T$ is invertible on $PB$. The continuous extension is $(f|_{PB})P$, unique by density.

Finally, (iii) confines the orbit to functionals factoring through the same finite-dimensional projection, giving (i).
\end{proof}

\paragraph{Comparison with automatic continuity.}
For a degree $d>0$ recurrence and fixed $s>0$, consider
\[
 B\longrightarrow \C^d,\qquad y\longmapsto
       \big(f(S(s)T^j y)\big)_{0\le j<d}.
\]
This intertwines $T$ with an invertible companion matrix. At each eigenvalue $\lambda$ of that matrix, $T-\lambda I$ has finite-codimensional range by compactness. Grabiner's criterion \cite[Theorem~3.1]{Grabiner} therefore gives continuity of this map. Formula~\eqref{eq:lift} obtains the common support and one extension for all $s$ at once. It never evaluates $f$ term by term on a norm-convergent expansion.

\subsection{Joint grades and logarithms}

Suppose the nonzero blocks split into joint finite-dimensional subspaces with commuting projections on which
\begin{equation}\label{eq:grade}
 S(t)R(\theta)=\e^{-\rho t+\ii\ell\theta}\exp(-tN),
 \qquad N\ \text{nilpotent}.
\end{equation}
Here $R$ is a commuting circle action and $\ell\in\Z$. For several rims, $S(t)$ can be the simultaneous shift, $\rho$ the sum of the orders, and $N$ the sum of the commuting nilpotents. In that case a joint block also carries the individual rim labels. Compactness is required for the simultaneous shift. A shift of just one rim need not be compact.

If $K$ is a continuous bilinear pairing for which the joint projections are self-transpose and the restriction to each block is perfect, the extension in Theorem~\ref{thm:finite} is $K(v,\cdot)$ for a unique finite sum $v$ of joint vectors. Indeed, represent the restriction to $PB$ there and use $K(v,x)=K(v,Px)$. To compare two choices, test against the union of their finite supports. Without a pairing one simply retains the dual vectors. A common dilation alone need not distinguish two labels with the same sum of orders.

On a contributing block let $\lambda=\e^{-h\rho}$. If $\lambda$ has multiplicity $m$ in $p$, the restricted functional annihilates $N^m$. Indeed, $T-\lambda I$ is $N$ times a polynomial in $N$ with nonzero constant term $-h\lambda$, and all other factors of $p$ are invertible on this block. This bounds the degree in logarithmic scale by $m-1$. It controls the common nilpotent, which can vanish on a vector even if its individual summands do not.

\begin{corollary}[Ordinary connectivity tests]\label{cor:ordinary}
Use the realization of \cite[Theorem~2.1]{Disk} for exact open cluster partitions of critical triangular site percolation on closed surfaces. Let $\mathcal H$ be the completed row space. On $\bigcup_{s>0} S(s)\mathcal H$, every linear response satisfying \eqref{eq:rec} is a finite sum of functionals on the joint radial and angular blocks of that realization. Conversely, every such finite sum has finite-dimensional dilation orbit.
\end{corollary}

\begin{proof}
In the cited realization, rows are surfaces with a parametrized rim, a positive collar offset, and marked points with prescribed incidences. A block of marked points either remains private or has a name shared across the cut. The experiment asks for the exact partition after closure. Its continuum normalization uses one inverse plane one-arm probability per mark at unit radius in the specified frames \cite[Section~1]{Disk}. The cited theorem gives a strongly continuous semigroup on the Hilbert completion, trace class at every positive length, with the splitting \eqref{eq:grade}. Trace class implies compactness. Apply Theorem~\ref{thm:finite} on this space, or on the closed invariant span of rows with a fixed number of shared names.
\end{proof}

This use of the earlier preprint is conditional on its realization theorem. The conclusion does not require an expansion of the identity by all spectral projections, nor a claim that every linear functional on an individual block is realized by a single lattice insertion.

\subsection{A dense family of tests}

\begin{proposition}\label{prop:dense}
Let $D_0\subset B$ be a dense linear subspace invariant under all $S(t)$. Suppose $f:D_0\to\C$ is linear and satisfies \eqref{eq:rec} on $D_0$. The same finite support conclusion holds if, for one $a>0$ and one $C<\infty$,
\begin{equation}\label{eq:bound}
                 |f(S(a)x)|\leq C\|x\|\qquad(x\in D_0).
\end{equation}
\end{proposition}

\begin{proof}
Extend $fS(a)$ continuously to $g$ on $B$. By density, $gp(T)=0$. Thus $g$ is supported on the projection $P$ from the proof of Theorem~\ref{thm:finite}. Choose an integer $n$ with $nh\geq a$. The functional $fT^n$ on $D_0$ equals $gS(nh-a)$ there. Since $p(0)\ne0$, there are polynomials $b,c$ with $z^n b(z)+p(z)c(z)=1$. On $D_0$ we obtain
\[
 f=fT^n b(T)=gS(nh-a)b(T).
\]
The right side is continuous on $B$ and factors through $P$.
\end{proof}

The bound in \eqref{eq:bound} is on arbitrary linear combinations. To see why density alone fails, let $S(t)e_j=\e^{-jt}e_j$ on $\ell^2$ for $j\ge1$. Each positive step is compact. Let $u_j=2^{-j}$ and take $D_0$ to be the span of the $e_j$ and the vectors $S(s)u$ for $s\ge0$. The latter are linearly independent modulo finitely supported sequences. Indeed, divide a putative dependence by $2^{-j}$ on a tail and use a Vandermonde matrix on consecutive indices. We may therefore prescribe
\[
 f(e_j)=0,\qquad f(S(s)u)=\e^{-s/2}.
\]
The orbit has dimension one, yet the functional has no continuous extension. At every positive time the truncations of $u$ contradict \eqref{eq:bound}.

\paragraph{What a single response can certify.}
To replace a field in a product, removing that insertion must leave an admissible exterior, and evaluation against it must be the specified response. If this holds with other new fields still present, one can replace them successively. Agreement on the old tests alone has less content. For example, give each connected surface component an independent fair sign, and multiply each new insertion by the sign of its component. Keep the parity of the number of such insertions on each unfinished component, adding parities on gluing. Average only upon closure. One insertion then vanishes against every old test, while two on the same component recover the old amplitude. This auxiliary experiment explains the substitution hypothesis. It makes no claim about hidden signs in the percolation model.

\section{Relative winding on a triangular torus}\label{sec:torus}

Let $h=\sqrt3$, $d=h/4$, and take an integer circumference $W\geq 4$. For $k\in\N$ use the rectangular torus
\[
 M_k=\R^2/\big(W\Z\times H_k\Z\big),\qquad H_k=(k+1)h.
\]
Run independent site percolation at density $1/2$ on the triangular lattice of mesh $\delta=1/(4n)$ with one horizontal edge direction, modulo the two periods. Use the lifts $p=(0,0)$ and $q_k=(0,d+kh)$ of the marks. The periods are lattice vectors and the marks are lattice sites. Increasing $k$ inserts cylinders of height $h$ between the marks. The complementary distance $H_k-(d+kh)=3h/4$ stays fixed.

For each configuration let $D_k\subset\Z^2$ consist of all $(u,v)$ for which an open walk lifts from $p$ to $q_k+(uW,vH_k)$. A closed endpoint or absence of a connection gives the empty set. If a first walk has label $a$, concatenating with a closed walk, and conversely reversing the first walk, gives $D_k=a+H$, where $H$ is the subgroup of loop displacements in the cluster of $p$.

A full turn is a change of marking, supported in a horizontal strip strictly between the marks. Choose its sign so that a lift adds $W$ to the horizontal coordinate on crossing the strip upwards. On lifted points its horizontal displacement is $W\psi(y)$, where $\psi(0)=0$, $\psi(d+kh)=1$ and $\psi(y+H_k)=\psi(y)+1$. Thus on labels the turn acts by
\begin{equation}\label{eq:shear}
                    (u,v)\longmapsto (u+v+1,v).
\end{equation}
The linear part is the usual shear on homology, as in \cite[Eq.~(15)]{Arguin}. The additional unit is the displacement of the reference arc. We transport the record in a fixed frame. No lattice symmetry under a continuous shear is assumed.

Fix $r=h/100$ and let $\pi_\delta$ be the plane probability that the origin has an open arm to Euclidean distance at least $r$. Write
\[
 b_{k,\delta}(j)=\pi_\delta^{-2}\,
       \mathbb P_{M_k}\{D_k=\{(j,0)\}\},\qquad j\in\Z .
\]
The event says that \emph{all} walks have the indicated displacement and at least one exists. It is stronger than the existence of a single walk with that displacement. Denote the right shift by $(Sa)(j)=a(j-1)$ on $\ell^1(\Z)$, using $S$ without a time parameter from now on. By \eqref{eq:shear}, after $m$ integer turns the corresponding sequence is $S^m b_{k,\delta}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[ink!4] (0,0) rectangle (11.4,3.2);
\foreach \x in {3.4,5.25,7.1,8.95}{
 \fill[sea!13] (\x,0) rectangle +(0.92,3.2);
 \draw[sea,line width=1.1pt] (\x+0.46,0) .. controls +(-.5,1.5) and +(.48,-1.2) .. (\x+0.46,3.2);
}
\draw[ink,thin] (0,0) rectangle (11.4,3.2);
\draw[ink,dashed] (0,1.55) -- (11.4,1.55);
\draw[sea,thick] (1.52,1.55) ellipse (.75 and 1.17);
\draw[clay,very thick] (1.52,1.04) .. controls (1.07,1.34) and (1.95,1.67) .. (1.52,2.06);
\fill[clay] (1.52,1.04) circle (2pt) node[right,black] {$p$};
\fill[clay] (1.52,2.06) circle (2pt) node[right,black] {$q_0$};
\node[above,sea] at (7.55,3.26) {disjoint bands for closed vertical circuits};
\node[below,clay] at (1.52,-.04) {local connection};
\node[below,ink] at (6.7,-.04) {opposite edges identified};
\node[above,ink] at (10.61,1.55) {cut};
\end{tikzpicture}
\caption{Two uses of closed paths. A surrounding circuit traps the marked cluster in a disk. Any one closed vertical circuit in the distant bands excludes nonzero horizontal displacement. The two estimates use separate events.}
\label{fig:barriers}
\end{figure}

\begin{lemma}[A dominant displacement]\label{lem:dominance}
There is a fixed integer $W$ and a constant $c>0$ such that, for all sufficiently fine meshes,
\begin{align}
 &\|b_{k,\delta}\|_1\le 1,\qquad b_{k,\delta}(0)\ge c_k>0
               \quad(k\in\N),\qquad c_0=c,\label{eq:bounds}\\
 &\pi_\delta^{-2}\mathbb P_{M_0}\{\exists (u,v)\in D_0:\ u\ne0\}<c/2 .
 \label{eq:dominance}
\end{align}
Here $c_k$ may decrease with $k$. The estimates for a fixed $k$ suffice in what follows.
\end{lemma}

\begin{proof}
Every connection supplies two arms to radius $r$. The arm events use only the sites in two disjoint embedded disks of radius $r+\delta$, so have joint probability $\pi_\delta^2$. The singleton events are disjoint. This gives the upper bound.

Use the Harris inequality and the critical Russo--Seymour--Welsh bounds in \cite[Section~2, Corollary~3]{Nolin}. We recall the gluing detail. A chain of overlapping lattice parallelograms of fixed shape can force a connection along a thin tube. Place a transverse crossing in each overlap, in a region traversed by both longitudinal crossings. Within each overlap the arcs must meet by planar separation. At a bend one can use a small rhombus crossed in both directions. In lattice coordinates this realizes a staircase inside any fixed open tube around a polygonal arc. Use the same junction at the start and end for a closed tube. There are finitely many crossings for each fixed tube, each with a lower bound independent of mesh. Their intersection has positive probability by Harris, also for closed sites by color symmetry.

In a thin embedded disk about the vertical reference segment, take open circuits about both marks between radii $r/3$ and $2r/3$. Connect the insides of these circuits by a chain of open crossings beginning and ending within radius $r/4$ of the marks. Require also the two arms to radius $r$. Each arm meets its circuit and the chain meets both. Harris gives an open connection of probability at least a constant times $\pi_\delta^2$. Surround the entire construction, including the disks used by the arms, by a closed circuit in a disjoint tube inside a slightly larger embedded disk. This costs a further positive factor by independence. The disks exist since the unused vertical gap is $3h/4$. In the lift of this larger disk containing $p$ the second mark is $q_k$. Every open walk stays inside, giving the singleton $\{(0,0)\}$. For $k=0$ the construction is fixed as $W$ increases. For larger $k$ repeat the same crossing pattern along the extra length, with the same upper threshold on the mesh.

For \eqref{eq:dominance}, place $N$ mutually disjoint vertical bands of a fixed width away from the reference segment and the two arm disks. In each, a closed circuit of vertical winding one has probability at least $\eta>0$, by the same gluing in a periodic tube. Any open walk of horizontal displacement $u$ followed by the reversed reference segment has algebraic intersection number $\pm u$ with such a circuit. Both parts avoid the circuit, so $u=0$. The band events are independent of one another and of the two arms. The left side of \eqref{eq:dominance} is at most $(1-\eta)^N$. Choose $N$ and then $W$ once so this is strictly below $c/2$.
\end{proof}

\section{The turn on a space of states}\label{sec:shift}

Take $W$ from Lemma~\ref{lem:dominance}. Use either the fixed-mesh sequences $b_k=b_{k,\delta}$ at sufficiently fine mesh, or any simultaneous coordinatewise subsequential limits $b_k(j)$ as $\delta\downarrow0$. Such limits exist along a common subsequence by countability and boundedness. Fatou's lemma and the fixed band estimate in the proof give
\begin{equation}\label{eq:dom}
  b_k\ge0,\qquad \|b_k\|_1\le1,\qquad b_k(0)>0,\qquad
  \sum_{j\ne0}b_0(j)<b_0(0)/2 .
\end{equation}
Only singleton masses are passed to the limit. There is no tightness assertion for the entire displacement law here.

\begin{definition}\label{def:real}
A bounded realization of these measurements consists of a complex Banach space $E$, an input $X\in E$, an invertible turn $U$ with $\sup_{j\in\Z}\|U^j\|<\infty$, a bounded length increment $A$ commuting with $U$, and a bounded linear readout $L:E\to\ell^1(\Z)$ satisfying
\begin{equation}\label{eq:data}
        LA^k U^j X=S^j b_k\qquad (k\in\N,\ j\in\Z).
\end{equation}
\end{definition}

The output is the list of all singleton masses with vertical displacement zero, so boundedness of $L$ is a total variation condition on this list. The increment adds the height $h$. No invertibility of $A$ or decay estimate on its powers is required. The boundedness of the integer powers of $U$ is natural when the norm takes a supremum over tests closed under re-marking.

There is always a realization of these data alone. In $\ell^\infty(\N;\ell^1(\Z))$ take $X=(b_k)_{k\ge0}$, use $S$ in every coordinate for $U$, let $A$ drop the first coordinate and let $L$ evaluate at zero. Restrict to the closed span of $A^kU^jX$. This construction records just the experiments in \eqref{eq:data}. A theory with more observables must be checked against Definition~\ref{def:real} in its own norm.

\begin{theorem}\label{thm:turn}
In every bounded realization let $E_0$ be the closed span of $A^kU^j X$. On $E_0$ the turn $U$ has an equivariantly complemented copy of the bilateral shift on $\ell^1(\Z)$. On $E$ the same copy is complemented, and the projection commutes with $U$ if $LU=SL$ on $E$. No $A^k$, $k\ge0$, is weakly compact on $E$. In particular, if $A$ is a positive-time step of a semigroup of bounded operators, no positive-time member of that semigroup is weakly compact.
\end{theorem}

\begin{proof}
On $E_0$ we have $LU=SL$ by \eqref{eq:data} and density. Write $\delta_j$ for the unit vectors in $\ell^1(\Z)$. The two-sided power bound makes
\[
 J:\ell^1(\Z)\longrightarrow E_0,\qquad
 Ja=\sum_{j\in\Z} a_j U^j X
\]
bounded. We have $UJ=JS$ and $LJ a=b_0*a$. By \eqref{eq:dom},
\[
 \|b_0-b_0(0)\delta_0\|_1<b_0(0)/2 .
\]
Thus convolution by $b_0$ is invertible by the norm geometric series. Its inverse commutes with $S$. Set $Q=J(LJ)^{-1}$. Then $LQ=I$ and $UQ=QS$. Consequently $QL$ projects $E$ boundedly onto the desired copy and has the stated commutation property. In particular the lower bound on a single displacement has given control of arbitrary absolutely summable linear combinations of turns.

If $A^k$ were weakly compact, the image under $LA^k$ of the bounded sequence $U^jX$, $j\to+\infty$, would have a weakly convergent subnet. But $S^j b_k$ tends to zero in every coordinate while the sum of its coordinates is the fixed positive number $\|b_k\|_1$. The coordinate evaluations and the sum are all continuous linear functionals on $\ell^1$. This is impossible. Finally, a weakly compact semigroup member would make every later member weakly compact by composition, including a sufficiently large power of $A$.
\end{proof}

A norm limit of finite-rank maps is compact. Thus one cannot recover positive propagation in this norm by a sequence of finite-rank operators. This conclusion allows weaker kinds of reconstruction. It also leaves open the classification of responses with finite dilation orbit in the winding experiment.

\subsection{Angular consequences}

On $E_0$ every $|z|=1$ gives an eigenfunctional of the turn by
\[
 \lambda_z(v)=\sum_{j\in\Z} z^j (Lv)_j,\qquad
 \lambda_z U=z\lambda_z .
\]
It is nonzero since $LQ=I$. For a specific conclusion about continuous angles, assume on $E$ that $LU=SL$ and that a strongly continuous group $R(\theta)$ has $R(2\pi)=U$. Assume also that $LR(\theta)X$ is coordinatewise nonnegative for every $\theta$. These are additional hypotheses on the geometric interpretation of intermediate angles.

\begin{corollary}
Under these additional hypotheses the dual action has an eigenfunctional of frequency $\xi$ for each real $\xi$ in some open interval containing zero.
\end{corollary}
\begin{proof}
Put $z=\exp(2\pi\ii\xi)$ and set
\[
 F_\xi(v)=\frac1{2\pi}\int_0^{2\pi}
      \e^{-\ii\xi\theta}\lambda_z(R(\theta)v)\,d\theta .
\]
The integrand is periodic. Translation gives $F_\xi R(s)=\e^{\ii\xi s}F_\xi$. The operators $R(\theta)$ are uniformly bounded on compact intervals by strong continuity and uniform boundedness. Hence $F_\xi$ is bounded and $F_\xi(X)$ depends continuously on $\xi$ by dominated convergence. At zero the integrand on $X$ is nonnegative, continuous and positive at $\theta=0$. Thus $F_0(X)>0$.
\end{proof}

\subsection{Finite transport records}

One may first reduce \emph{every} displacement modulo $m$ and then test whether the resulting set is a singleton $\{(j,0)\}$ in $(\Z/m)^2$, for $j\in\Z/m$. Different configurations with different singleton labels, including different vertical displacements divisible by $m$, can give the same projected singleton. Thus folding the horizontal index of $b_0$ alone need not give this measurement. Let $a_m$ be the vector of these normalized masses on $M_0$ at fixed mesh or along a coordinatewise limit. For all $m\ge2$,
\[
 a_m(0)\ge c,\qquad \sum_{j\ne0}a_m(j)<c/2 .
\]
The first inequality follows from the original singleton. For the second, any event on the left supplies a walk with nonzero horizontal displacement before reduction, so \eqref{eq:dominance} applies to their union. Its strict uniform margin survives the limit. The shear \eqref{eq:shear} cycles the indicated singletons. The same convolution inverse on $\Z/m$ shows the $m$ resulting measurement vectors are independent. For these reduced data, suppose a linear readout of $U_m^jX_m$ gives the cyclic shift by $j$ of $a_m$ and $U_m^m=I$. The span of those $m$ translates then carries the regular cyclic representation. All $m$ turn characters occur. The finite conclusion requires its own estimate because identifying displacements can increase singleton mass.

\section{Which part of a connection is being measured?}

An integer winding label in a diagram algebra already occurs, for example, in Green's description of affine Temperley--Lieb diagrams with through-strings \cite[Lemma~3.2.4]{Green}. Likewise, unmarked homology and the number of noncontractible clusters are the observables in the square-lattice analysis of \cite{Potts}. Neither the availability of an integer label nor a list of homology probabilities gives the lower bound on linear combinations of \emph{marked} transports used here. The probabilistic input to that bound is the dominance of a single relative displacement over all its competitors in the same geometry.

For ordinary partitions, a positive collar allows the recurrence to be inverted on the spectral complement without leaving the space of test inputs. For relative winding, a cylinder with any fixed number of added height increments still transmits a distinguishable translate of one summable sequence. The two conclusions are compatible because forgetting winding collapses all the turn translates of the same experiment. A field theory that keeps both measurements must specify which tests its norm controls. Establishing the required bound for a new microscopic probe, and constructing a spectral description compatible with full winding, remain separate problems.

\section*{AI assistance}
AI tools assisted with developing the arguments, searching the literature, drafting the manuscript and conducting separate checks of the proofs. These checks are internal. The mathematical arguments in this paper are given in full for the stated inputs.

\end{document}